\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amssymb,microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={A 30-cell nonobtuse cover of the four-sphere and a 33-part Borsuk bound in dimension seven},
  pdfauthor={Shiwei Chen},
  pdfsubject={Metric geometry, MSC 2020 52A20, 52C17}
}
\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\pos}{pos}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\SO}{SO}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\title[A nonobtuse cover and a Borsuk bound in dimension seven]{A 30-cell nonobtuse cover of the four-sphere and a 33-part Borsuk bound in dimension seven}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 18, 2026}
\subjclass[2020]{52A20, 52C17}
\keywords{Borsuk's problem, nonobtuse spherical cover, minimum enclosing ball}

\begin{document}

\begin{abstract}
We cover the unit four-sphere by 30 closed sets, each with nonnegative
inner products between all its points. The section $x_1+x_2+x_3=0$ of a
six-dimensional parity construction needs only six signed axes and 24
even sign words. Via a two-contact reduction, every bounded set of
positive diameter in $\R^7$ can therefore be partitioned into at most
33 parts of strictly smaller diameter; if two points of its closure on
the minimum enclosing sphere realize the diameter, 32 parts suffice.
\end{abstract}

\maketitle

\section{Borsuk partitions in dimension seven}

For a bounded set $K\subset\R^d$ with $D=\diam K>0$, let $b(K)$ be the
least number of parts in a partition of $K$ into sets of diameter less
than $D$. Write $b(d)=\sup_K b(K)$. Borsuk~\cite{Borsuk} asked whether
$d+1$ parts always suffice; Kahn and Kalai~\cite{KahnKalai} disproved
this in high dimensions, while Lassak~\cite{Lassak} established the
general upper bound $b(d)\le 2^{d-1}+1$ via spherical covers. A \emph{contact} of $K$ is a point of
$\overline K$ on the boundary of its minimum enclosing ball. All balls
are closed. A \emph{diametral contact pair} consists of two contacts at
distance $D$.

For $m\ge1$, let $N_m$ be the least $k$ for which the unit sphere
$S^{m-1}\subset\R^m$ is the union of $k$ closed cells
$C_i\subset S^{m-1}$, each \emph{nonobtuse} in the sense that
$x\cdot y\ge0$ for every $x,y\in C_i$.

\begin{theorem}\label{thm:main}
One has $N_5\le30$ and hence $b(7)\le33$. If a bounded set
$K\subset\R^7$ of positive diameter has a diametral contact pair,
then $b(K)\le32$.
\end{theorem}

The link between the two bounds is the two-contact method of
NerimoZ~\cite[\S\S1--6]{NerimoZ}.
In dimension seven it gives
$N_5+3$ parts in general and $N_5+2$ in the diametral contact case.
In the version of December~13, 2026, NerimoZ uses the 32 orthants
of $\R^5$ to obtain 35 and 34 parts, respectively. We save two parts in each case
by changing the transverse cover. Section~\ref{sec:section} constructs
it, and Appendix~\ref{sec:contacts} gives the full argument for these
cones, including the rotation and tilt needed for strictness.

Tolmachev~\cite[Proposition~5.2 and Theorem~2]{Tolmachev} obtained
$b(7)\le45$ using 44 labels in six coordinates. His separate cover
of $S^4$ by 30 cells \cite[Proposition~5.3]{Tolmachev} guarantees an
inner product of at least $-3/40$, but is not nonobtuse.
Here we use his six-coordinate labels with the parity
assignment and generators of NerimoZ~\cite[\S\S5--6]{NerimoZ}.

In dimension four, Arman et al.~\cite{Arman} obtained seven parts,
and Chalmers~\cite{Chalmers} and Tolmachev~\cite{Tolmachev} independently
obtained six. For five parts under restrictions on the circumradius,
see \cite{Cheng,Xiang}. In dimension six, Pullagurla~\cite{Pullagurla}
obtained 28 parts. Petkov~\cite{Petkov} gives an explicit squared
diameter factor $9999/10000$ with 27 and 79 parts in dimensions six
and eight, respectively. The corresponding counts in \cite{NerimoZ}
are 19 and 47, without an explicit factor.

\section{The hyperplane section}\label{sec:section}

Put $h(x)=x_1+x_2+x_3$, $H=\ker h\subset\R^6$ and $S_H=H\cap S^5$.
With its induced metric $H$ is Euclidean five-space. A sign word
$\omega\in\{-1,1\}^6$ is \emph{even} if $\prod_i\omega_i=1$ and
\emph{odd} otherwise. It is \emph{mixed} in the first triple if
$\omega_1,\omega_2,\omega_3$ are not all equal.

\begin{proposition}\label{prop:section}
There are 30 finitely generated nonobtuse cones in $H$ whose
intersections with $S_H$ form a closed cover of $S_H$.
\end{proposition}

\begin{proof}
Of the 12 signed axes and 32 even words, keep the axes $(i,\sigma)$
with $4\le i\le6$ and $\sigma=\pm1$, and the even words mixed in the
first triple. Each of the six mixed triples has four completions of
even parity, so we keep $6+24=30$ labels.

\smallskip
\noindent\emph{Which labels are needed?}
First take $x\in S_H$ with all coordinates nonzero and all their
absolute values distinct. These points are dense, since none of the
linear forms $x_i$ or $x_i\pm x_j$ for $i\ne j$ is a multiple of $h$.
Write
\[
 \omega_i=\sgn(x_i),\qquad X_i=|x_i|,\qquad
 a=\min_i X_i,\qquad B_i=\sum_{j\ne i}X_j .
\]
Use any axis $(i,\omega_i)$ passing the test
\[
 X_i\ge B_i \quad\text{if $\omega$ is even},\qquad
 X_i\ge B_i-3a \quad\text{if $\omega$ is odd}.
\]
If no axis passes, use $\omega$ itself in the even case. In the odd
case reverse the sign at the unique minimum to get an even word.

For $\{i,j,k\}=\{1,2,3\}$ we have $X_i\le X_j+X_k$, while
$X_4+X_5+X_6>3a$. Thus $B_i-X_i>3a$ and neither test selects $i$.
The first triple has both signs. Its lone sign occurs at a coordinate
whose magnitude equals the sum of the other two magnitudes and
strictly exceeds each of them. Hence the minimum lies elsewhere.
Flipping either majority sign leaves the triple mixed, as does
flipping a sign outside the triple. This proves that the rule uses
only retained labels, including when an axis test is an equality.

\smallskip
\noindent\emph{Axis cones.}
Write $\pos F$ for all nonnegative linear combinations of the finite
set $F$. For $(i,\sigma)$ put $y=\sigma x$. This isometry preserves
parity because there are six coordinates, and $y_i=X_i$. In these
coordinates use the standard basis $(e_i)$ and take the positive hull
of the $1+10+16$ vectors
\[
 e_i,\qquad e_i\pm e_j\ (j\ne i),\qquad
 2e_i+\sum_{j\ne i}\epsilon_j e_j
 \quad\left(\epsilon_j=\pm1,\quad\prod_{j\ne i}\epsilon_j=-1\right).
\]
The first two types generate every $y$ with
$y_i\ge\sum_{j\ne i}|y_j|$. Give $e_i+\sgn(y_j)e_j$ coefficient
$|y_j|$ for each $y_j\ne0$, $j\ne i$, and give $e_i$ the remaining
coefficient $y_i-\sum_{j\ne i}|y_j|$. This covers
the even case. For odd input subtract $a$ times the last vector with
$\epsilon_j=\sgn(y_j)$. The remainder has $i$th coordinate $X_i-2a$
and other magnitudes $X_j-a$, with
\[
 (X_i-2a)-(B_i-5a)=X_i-B_i+3a\ge0 .
\]
Two vectors of the third kind differ in an even number of the five
signs, at most four. Their product is at least $4+5-8=1$. A signed pair
has product at least $2-1$ with a vector of the third kind and at least $1-1$
with another signed pair. Products with $e_i$ are positive.

\smallskip
\noindent\emph{Word cones.}
For a retained word $w$ put $y_i=w_ix_i$. In these coordinates take
the positive hull of the $15+6+30$ vectors
\[
 e_i+e_k\ (i<k),\qquad
 q_j=\mathbf 1-2e_j\ (1\le j\le6),\qquad
 q_j+e_i\ (i\ne j),
\]
where $\mathbf 1$ has all entries one. A pair sum has nonnegative
product with every generator, since any negative coordinate is $-1$
and all the other coordinates of that generator are at least one.
For $j\ne k$, $q_j\cdot q_k=2$, and either optional increment can
lower the product by at most one. Vectors with the same negative
position have matching signs.

Call $b\ge0$ balanced if $b_i\le\sum_{k\ne i}b_k$ for every $i$.
Every balanced vector lies in the cone of the pair sums. This is
immediate for zero. Otherwise normalize the sum to two. The resulting
point belongs to $[0,1]^6\cap\{\sum_i b_i=2\}$. If any coordinates
are fractional, at least two are. Varying two of them in opposite
directions to the two endpoints of the allowed interval expresses
the point as a convex combination of points with fewer fractional
entries. Iteration leaves only the pair sums. This handles even input,
for which $y$ is balanced.

For odd input let $j$ be the flipped minimum. Then $y_j=-a$ and
$y_i=X_i$ for $i\ne j$. Write $b=y-aq_j$, so $b_j=0$ and
$b_i=X_i-a\ge0$ otherwise. Failure of the odd axis tests gives
\[
 b_i-\sum_{k\ne i}b_k=X_i-B_i+4a<a\qquad(i\ne j).
\]
Let $E=\max\{0,2\max_k b_k-\sum_k b_k\}$. If $E=0$, then $b$ is
balanced and $y=aq_j+b$ already suffices, including when $b=0$.
If $E>0$, exactly one index $i$ carries more than half the sum of $b$.
Then $i\ne j$ and $0<E=b_i-\sum_{k\ne i}b_k<a$. Now
\[
 y=(a-E)q_j+E(q_j+e_i)+(b-Ee_i).
\]
The last vector is nonnegative and balanced. Its new $i$th entry is
the sum of all the others, hence dominates each one.

\smallskip
\noindent\emph{Boundary points and section generators.}
Undo the isometry for each label $\lambda$, and let $F_\lambda$ be
its generators in the original coordinates. The cone
$C_\lambda=\pos F_\lambda$ is nonobtuse by bilinearity. It is closed
because for $c_g\ge0$,
\[
 \Big\|\sum_g c_g g\Big\|^2\ge\sum_g c_g^2\|g\|^2 .
\]
Thus a convergent sequence has bounded coefficients and a subsequence
on which all coefficients converge. Put $Q_\lambda=C_\lambda\cap H$.
The finite union of the closed cells $Q_\lambda\cap S_H$ contains the
dense set above, and hence covers every point of $S_H$, including zero
coordinates and ties. By homogeneity the cones cover all of $H$.

Explicitly, $Q_\lambda$ is generated by the $g\in F_\lambda$ with
$h(g)=0$ together with
\[
 (-h(v))u+h(u)v,\qquad u,v\in F_\lambda,\quad h(u)>0>h(v).
\]
These vectors lie in $Q_\lambda$ and are nonzero since $u\cdot v\ge0$.
Indeed, for $x=\sum_{g\in F_\lambda}c_g g\in H$ with $c_g\ge0$, put
\[
 M=\sum_{h(u)>0}c_u h(u)=\sum_{h(v)<0}c_v(-h(v)).
\]
If $M=0$ only zero-height generators have positive coefficients.
Otherwise distributing the two equal sums gives
\[
 x=\sum_{h(g)=0} c_g g+
   \sum_{h(u)>0>h(v)}
   \frac{c_uc_v}{M}\bigl((-h(v))u+h(u)v\bigr).
 \qedhere
\]
\end{proof}

The proposition proves $N_5\le30$. Theorem~\ref{thm:main} then follows
by combining Proposition~\ref{prop:section} with the two-contact
reduction in Appendix~\ref{sec:contacts}, which specializes the method
of \cite[\S\S1--4]{NerimoZ} to the 30 cones $Q_\lambda$.

\appendix
\section{The two-contact argument in dimension seven}\label{sec:contacts}
\numberwithin{equation}{section}

We specialize the construction of NerimoZ~\cite[\S\S1--4]{NerimoZ}
to the 30 cones of Proposition~\ref{prop:section}. Except in the
antipodal case, the two chosen contact vectors span a plane. We cut
off two or three caps and cover the remaining set, called the core,
according to the component perpendicular to this plane.

\subsection{Normalization and distances}
Replace the given set by its compact closure $K$, which has the same
diameter. It suffices to cover $K$ by compact classes containing no
diameter pair. Each nonempty class then attains a maximum distance
strictly below the diameter. Restricting to the original set and assigning
each point to its first available class gives the desired partition,
even if the original diameter is never attained.

The farthest distance to $K$ is continuous in the center and tends to
infinity with its norm, so a minimum enclosing ball exists. Two distinct
minimizing centers would give a smaller radius at their midpoint by the
parallelogram identity. Normalize this ball to the unit ball about zero
and write $D=\diam K$ in these units. We claim that the convex hull of
the contacts $K\cap S^6$ contains zero.
Indeed, any convex combination of contacts reduces to at most eight
terms. If there are more, subtract a multiple of an affine dependence
from the positive coefficients until one vanishes, and repeat. Thus the
convex hull is compact. If it missed zero, its nearest point $u$ to
zero would satisfy $u\cdot x\ge\|u\|^2>0$ at all contacts, by minimizing
on segments from $u$. Moving the center to $\delta u$ for small
$\delta>0$ would decrease squared distances uniformly where
$u\cdot x>\|u\|^2/2$. On the compact complement in $K$ all distances
would stay uniformly below one, contradicting minimality.

Write $0=\sum_i\lambda_i u_i$ with at most eight contacts, positive
weights and $\sum_i\lambda_i=1$. For a largest weight $\lambda_i\ge1/8$,
taking the product with $u_i$ gives
\[
 \min_{j\ne i} u_i\cdot u_j
 \le-\frac{\lambda_i}{1-\lambda_i}\le-\frac17 .
\]
Consequently $D^2=2+2\alpha$ with $1/7\le\alpha\le1$. If $\alpha=1$,
every diameter joins antipodal unit vectors. Assigning $x$ to class $k$
when the $k$th entry of $(0,x_1,\ldots,x_7)$ is maximal gives eight
closed classes: a label maximizing at both $x$ and $-x$ would also
minimize at $x$, making every entry zero.

Suppose $\alpha<1$. Choose diametral contacts $p,q$ if possible,
and otherwise a pair as above. Put $p\cdot q=-a$, so
$1/7\le a\le\alpha$, with $a=\alpha$ for the diametral choice.
Using the directions of $p+q$ and $p-q$ as the first two axes,
identify the orthogonal complement isometrically with $H$ and write
\[
 p=(r,s,0),\quad q=(r,-s,0),\qquad
 r=\sqrt{\frac{1-a}{2}},\quad s=\sqrt{\frac{1+a}{2}},\quad
 T=\sqrt{\frac{1-\alpha}{2}} .
\]
For $x=(z,t,X)$ and $y=(w,b,Y)$ in $K$, write $U=|t|$, $V=|b|$ and
\[
 d_x=\frac{1-\|x\|^2}{2},\quad
 E_x=\alpha+d_x+rz-sU,\quad
 G=G(x,y)=\alpha+d_x+d_y+zw-UV ,
\]
with $d_y,E_y$ defined analogously. We have $d_x\ge0$ and
$E_x\ge0$ by the ball constraint and the two distance bounds to
$p,q$, respectively. Expansion gives
\begin{align}
 \frac{D^2-\|x-y\|^2}{2}
   &=G+(tb+UV)+X\cdot Y\ge G+X\cdot Y, \label{eq:deficit}\\
 G &= E_x+(s-V)U+z(w-r)+d_y . \label{eq:split}
\end{align}
In particular, the inequality in \eqref{eq:deficit} is an equality
when $U=0$. If $X,Y$ belong to a common nonobtuse cone, $G>0$
rules out a diameter. Also, for a diameter pair,
\[
 \left\|\frac{x+y}{2}\right\|^2=T^2-d_x-d_y\le T^2 .
\]
Thus a closed cap $K\cap\{x:n\cdot x\ge h\}$ of normalized height
$h/\|n\|>T$ contains no diameter pair, since the midpoint of any
two points in this cap has norm greater than $T$.

We will use one elementary estimate twice. Suppose $U,V\le s$,
$f(z),f(w)\ge0$, $U\le f(z)+d_x/s$ and $V\le f(w)+d_y/s$.
Set $U_0=\min\{U,f(z)\}$ and $V_0=\min\{V,f(w)\}$. Then
\[
 UV-U_0V_0=(U-U_0)V+U_0(V-V_0)\le d_x+d_y ,
\]
so
\begin{equation}\label{eq:clip}
 G\ge\alpha+zw-f(z)f(w).
\end{equation}

\subsection{Three caps when the contacts are closer than the diameter}
Here $a<\alpha$, so $r>T$. Impose $z\le T$ and two further cuts
of normalized height $T$. We first prove that $G>0$ for every pair
in this closed core.

If $\alpha>1/3$, take $|t|\le T$. Then $U,V\le T<s$. For $zw\ge0$,
$G\ge\alpha-T^2=(3\alpha-1)/2>0$. Otherwise exchange the points
if necessary to have $z<0<w$. Then \eqref{eq:split} gives
$G\ge z(w-r)>0$.

For $1/7\le\alpha\le1/3$, put
\[
 u=\tfrac12\sqrt{1-3\alpha},\qquad v=\tfrac12\sqrt{1+\alpha},
 \qquad uz\pm vt\le T^2 .
\]
Indeed $u^2+v^2=T^2$, and $v^2-u^2=\alpha$. We need
\begin{equation}\label{eq:cross}
 sv-ru>\alpha .
\end{equation}
The left side increases with $a$, so test $a=1/7$, where the required
inequality is
\[
 2\sqrt{1+\alpha}>\sqrt{3(1-3\alpha)}+2\sqrt7\,\alpha .
\]
Squaring gives $1+13\alpha-28\alpha^2>4\alpha\sqrt{21(1-3\alpha)}$.
The left side is positive since $28\alpha<13$. Squaring once more
reduces the claim to $P(\alpha)>0$, where
\[
 P(t)=(1+13t-28t^2)^2-336t^2(1-3t)
     =1+26t-223t^2+280t^3+784t^4 .
\]
For $\xi\ge0$, direct expansion gives
\[
 (1+\xi)^4P\left(\frac{1/7+\xi/3}{1+\xi}\right)
 =\frac{64}{49}+\frac{64}{21}\xi+\frac{464}{441}\xi^2
   +\frac{608}{189}\xi^3+\frac{400}{81}\xi^4 .
\]
This covers $[1/7,1/3)$, and the leading coefficient gives
$P(1/3)=400/81>0$ at the remaining endpoint.

We next show $U<s$. Otherwise $E_x\ge0$ and
$2d_x\le1-z^2-s^2$ give
\[
 2rz\ge3s^2-1-2\alpha+z^2\ge1/21+z^2 ,
\]
using $s^2\ge4/7$. Hence $z>0$. For $\alpha\ge1/5$ this implies
$uz+vU\ge vs\ge\sqrt{6/35}>2/5\ge T^2$. For $\alpha<1/5$ we have
$2z>2rz>11/35$ since $r<1$, while $u>3/10$ and
$vs\ge\sqrt{8/49}>2/5$. Thus
\[
 uz+vU>\frac{11}{70}\frac{3}{10}+\frac25
 =\frac{313}{700}>\frac37\ge T^2 .
\]
Both conclusions violate a cut. Thus $U,V<s$. If either height is
negative, say $z<0$, then \eqref{eq:split} again gives
$G\ge z(w-r)>0$.

For $0\le z,w\le T$ put
\[
 f(z)=\min\left\{\frac{\alpha+rz}{s},\,\frac{T^2-uz}{v}\right\}.
\]
At $z=u$ the first expression is strictly below the second, which is
$v$, by \eqref{eq:cross}. At $z=T$ the first exceeds $s$ since
$\alpha+rT-s^2=(r-T)(r+2T)>0$, and the second is at most $v<s$.
The first increases strictly and the second is nonincreasing
(constant at $\alpha=1/3$). They meet at a unique $e\in(u,T)$,
and $0<f(z)\le f(e)\le v$ throughout. The cuts and $E_x,E_y\ge0$
give the hypotheses of \eqref{eq:clip}. Its right side is affine in
each variable separately on each rectangle of the grid $\{0,e,T\}^2$.
At vertices with a zero coordinate it is at least $\alpha(1-v/s)>0$
since $f(0)=\alpha/s$. At every other vertex it is at least
$\alpha+e^2-v^2=e^2-u^2>0$. Interpolation first in one coordinate
and then in the other gives $G>0$ throughout.

In both ranges we may increase the three thresholds simultaneously
by a sufficiently small $\delta>0$ and retain $G>0$. Otherwise a
sequence of violating pairs as $\delta\downarrow0$ would have a limit
pair in the original core, contradicting continuity of $G$.
The three closed caps obtained by reversing the relaxed inequalities
have normalized height greater than $T$. Cover the enlarged core
by the 30 compact classes $X\in Q_\lambda$, allowing $X=0$ in all
of them. Equation~\eqref{eq:deficit} excludes diameters in every
class. Together these give 33 parts.

\subsection{Equality for diametral contacts}
Now $a=\alpha$, $r=T$ and $D=2s$. The farther of $p,q$ from $x$
gives
\[
 (z-r)^2+(s+U)^2+\|X\|^2\le4s^2 .
\]
Thus $U\le s$, with equality only at $p,q$. Also $z\ge z_0=r-\sqrt3\,s$,
with equality only at $x_0=(z_0,0,0)$.

For $x,y\in K\setminus\{p,q\}$ with $z,w\le r$ we have $G\ge0$.
Equality holds precisely when, up to interchange,
\begin{equation}\label{eq:locus}
 z\le-\alpha/r,\quad U=0,\quad d_x=-\alpha-rz,
 \qquad w=r,\quad d_y=0 .
\end{equation}
Indeed, if $z<0$, all terms of \eqref{eq:split} are nonnegative.
Since $V<s$, vanishing requires $U=0$, $w=r$, $d_y=0$ and $E_x=0$,
which give exactly \eqref{eq:locus}. The case $w<0$ is symmetric.
For $z,w\in[0,r]$, use \eqref{eq:clip} with
$f(z)=(\alpha+rz)/s\le s$, as allowed by $E_x,E_y\ge0$. It gives
\[
 G\ge\alpha+zw-\frac{(\alpha+rz)(\alpha+rw)}{s^2}
   =\frac{\alpha(r-z)(r-w)}{s^2}.
\]
For equality at zero we would need, say, $w=r$.
Then \eqref{eq:split} forces $U=0$, giving $G\ge\alpha>0$.

On \eqref{eq:locus} the transverse norms satisfy
\[
 \|X\|^2=1+2\alpha+2rz-z^2=3s^2-(z-r)^2,\qquad
 \|Y\|^2=s^2-V^2>0 .
\]
Thus $X=0$ occurs only at $x_0$. The conditions on $x$ and $y$ in
\eqref{eq:locus} define two independent families in $K\setminus\{p,q\}$.
For every cross-pair, $G=0$ and $U=0$, so \eqref{eq:deficit} gives
\[
 X\cdot Y=\frac{D^2-\|x-y\|^2}{2}\ge0 .
\]
Let $A,B\subset S_H$ be the closures of the directions of the nonzero
$X$ and $Y$ in the respective families. By continuity every element of
$A$ has nonnegative product with every element of $B$.

\begin{lemma}\label{lem:rotate}
There is a rotation $R\in\SO(H)$ such that no orthogonal pair in
$A\times B$ lies in a common cone $RQ_\lambda$.
\end{lemma}

\begin{proof}
For each $Q_\lambda$ take the finite generator list in $H$ from
Proposition~\ref{prop:section}. Consider all spans $W\subset H$ of
subsets of a single such list. If an orthogonal pair $u,v$ shares
$RQ_\lambda$, express $R^{-1}u$ as a nonnegative combination of
the generators. Each rotated generator has nonnegative product with
$v$, so every one used with positive coefficient is perpendicular
to $v$. These generators before rotation span a $W$ with
$u\in RW$ and $v\in(RW)^\perp$.

For each of these finitely many $W$, it suffices to show that the set
\[
 \mathcal U_W=\{R\in\SO(H): A\cap RW=\varnothing
                  \ \text{or}\ B\cap(RW)^\perp=\varnothing\}
\]
is open and dense, since finitely many open dense sets have dense
intersection. Openness follows by compactness of $A,B$, as witnesses
to failure persist along a convergent subsequence.

Given a nonempty open $\Omega\subset\SO(H)$, put $L=\operatorname{span}A$
and choose $R_0\in\Omega$ minimizing $k=\dim(L\cap R_0W)$.
If either intersection in the definition of $\mathcal U_W$ is empty,
we are done. Otherwise take $u\in A\cap R_0W$ and a basis $u_i$ of
$L$ drawn from $A$. For small $\delta>0$, rotate $u$ to the unit
direction of $u+\delta\sum_i u_i$ in their plane, fixing its orthogonal
complement. In the collinear case the directions agree for small
$\delta$, so take the identity, also when $\dim L=1$.
Denote this rotation by $S$. Then $SL=L$ and $R_1=SR_0$ is still
in $\Omega$ with $\dim(L\cap R_1W)=k$.

If $v\in B\cap(R_1W)^\perp$, then
$0=v\cdot u+\delta\sum_i v\cdot u_i$. All terms are nonnegative,
so $v\perp L$. Choose a unit $e\in L\cap R_1W$, possible since
$k\ge1$. Postcompose $R_1$ with a small rotation through a nonzero
angle $\theta$ from $e$ towards $v$, obtaining $R_2\in\Omega$.
Since $v\perp R_1W$, we have
\[
 R_2W=(R_1W\cap e^\perp)\oplus
               \R(\cos\theta\,e+\sin\theta\,v).
\]
Every vector in $L$ is perpendicular to $v$, so its coefficient
along the new direction must vanish if it lies in $R_2W$.
Thus $\dim(L\cap R_2W)=k-1$, a contradiction. Hence
$B\cap(R_1W)^\perp=\varnothing$, proving density.
\end{proof}

Write $\mathcal C_1,\ldots,\mathcal C_{30}$ for the rotated cones.
If $x,y\in K\setminus\{p,q\}$ form a diameter with $z,w\le r$ and
$X,Y$ in any common $\mathcal C_i$, then \eqref{eq:deficit} forces
$G=0$ and $X\cdot Y=0$. By \eqref{eq:locus} and
Lemma~\ref{lem:rotate}, after interchange we must have $X=0$,
hence $x=x_0$, $w=r$ and $d_y=0$.

\subsection{Two tilted caps}
In both cases below take $0<\epsilon<s/(2r)$ and use the two closed
caps in $K$ given by
\begin{equation}\label{eq:caps}
 z+\epsilon(\pm t+k\cdot X)\ge r(1+2\epsilon^2).
\end{equation}
Reverse both weak inequalities in \eqref{eq:caps} and intersect
with $K$ to define the core. At $p$ and $q$ the larger left side is $r+\epsilon s$,
strictly above the threshold. Hence neither contact lies in the core.
We take $k=0$ or $\|k\|=1$, so the normalized heights are respectively
$r(1+2\epsilon^2)/\sqrt{1+\epsilon^2}$ and $r\sqrt{1+2\epsilon^2}$.
Both exceed $r=T$, making both caps strictly shorter than $D$.

\smallskip
\noindent\emph{If $x_0\notin K$, take $k=0$.}
A diameter within one core class $X\in\mathcal C_i$ would require
one height, say $w$, to exceed $r$. If such pairs existed for
arbitrarily small $\epsilon>0$, take $\epsilon\downarrow0$ and pass
to a convergent subsequence of pairs with a fixed cone index. The
core inequalities give $0<w-r\le2r\epsilon^2$, $V\le2r\epsilon$ and
$z\le r(1+2\epsilon^2)$. At the limit the pair still realizes $D$,
the two transverse components still share a closed cone, and
$z\le r$, $w=r$, $V=0$. Thus $y$ is neither $p$ nor $q$.
Nor can $x$ be either contact, since
$G(p,y)=G(q,y)=s^2+d_y>0$ at the limit. The conclusion following
Lemma~\ref{lem:rotate} would give $x_0\in K$, a contradiction.
Hence for small enough $\epsilon$ the 30 core classes and two caps suffice.

\smallskip
\noindent\emph{If $x_0\in K$, tilt towards the first cone.}
Let $g_j$ be its unit generators and set $k=c_0\sum_jg_j$, where
$c_0=1/\|\sum_jg_j\|$. Nonobtuseness gives $k\cdot g_j\ge c_0>0$.
By nonnegative combination and the triangle inequality,
$k\cdot X\ge c_0\|X\|$ throughout $\mathcal C_1$.

First consider a core diameter whose transverse components share
\emph{any} rotated cone. We claim that, up to interchange,
\begin{equation}\label{eq:exception}
 x=x_0,\qquad w\ge r,\qquad d_y=-z_0(w-r).
\end{equation}
For $z,w\le r$ this was proved above. Otherwise suppose $w>r$.
Since $(z_0-r)^2=3s^2$, comparison with $x_0$ gives
\[
 d_y+z_0(w-r)=\frac{4s^2-\|y-x_0\|^2}{2}\ge0 .
\]
Now \eqref{eq:split} becomes
\[
 G=E_x+(s-V)U+(z-z_0)(w-r)+\bigl(d_y+z_0(w-r)\bigr).
\]
Every term is nonnegative. By \eqref{eq:deficit} all must vanish,
so $z=z_0$, forcing $x=x_0$, and \eqref{eq:exception} follows.

In the first cone the core inequality for $y$ now gives
\[
 V+c_0\|Y\|\le2r\epsilon,\qquad 0\le w-r\le2r\epsilon^2 .
\]
For diameters in this class along a sequence $\epsilon\downarrow0$,
\eqref{eq:exception} would give $d_y\to0$, whereas
\[
 1-2d_y=w^2+V^2+\|Y\|^2\longrightarrow r^2<1 .
\]
Fix a small positive $\epsilon$ for which the first class has no
diameter. Enlarge it by all core points with $\|X\|\le\eta$.
For some $\eta>0$ this preserves strictness, since the enlarged
compact classes decrease to the first class as $\eta\downarrow0$
and any sequence of diameter pairs would have a limiting diameter
there. In each other class keep only points with $\|X\|\ge\eta$.
These compact classes exclude $x_0$ and therefore every diameter by
\eqref{eq:exception}. The core remains covered. Adding the two caps
gives 32 parts and completes the proof.\hfill$\square$

\subsection*{Code Availability}
The companion \texttt{verify\_certificates.py} checks the 240 sign
and minimum patterns allowed by the lone-sign exclusion, the odd
axis generators, and all $66{,}798$ ordered inner products among the
ambient generators (together with the $2{,}380{,}326$ section-ray
products on $8{,}106$ rays as a consistency fingerprint). It also
reconstructs $5{,}000$ seeded generic integer points of $H$ explicitly
as nonnegative rational combinations of generators of their assigned
cells, exercising all 30 labels, and checks the quartic expansion and
rational inequalities in the three-cap argument. All calculations use
integers or exact fractions.

\subsection*{AI Declaration}
Generative language models assisted with the search for the hyperplane
section, development and checking of the proofs, editing of the
manuscript, and preparation of the verification code. The author takes
full responsibility for the statements, proofs, references, and code.

\end{document}